\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,xcolor,fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Stationary preparation of a QWZ band as the gap closes},pdfauthor={Lin Tao}}
\definecolor{navy}{HTML}{163651}
\definecolor{teal}{HTML}{006B65}
\newcommand{\head}[1]{\par\medskip{\large\sffamily\bfseries\color{navy}#1\par}\smallskip}
\newcommand{\sub}[1]{\par\smallskip{\sffamily\bfseries\color{teal}#1\par}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\mathbf 1}
\begin{document}
{\LARGE\sffamily\bfseries\color{navy}Stationary preparation of a QWZ band\par
as the gap closes\par}
\medskip
{\large Lin Tao\par}
{\small Independent Researcher, Shanghai, China\par}
{\small teller.lin@outlook.com; ORCID: 0009-0004-1291-515X\par}
\medskip
{\color{teal}\sffamily 19 December 2026\quad /\quad Zero twists, two orbitals per cell}
\head{1\quad Result and physical assumptions}
On the periodic $L\times L$ square take $k=(x,y)$ with both components in $2\pi\{0,\ldots,L-1\}/L$. Fix
\[
 \gamma=L^{-1/2},\quad m=2-\gamma,\quad
 H_0(k)=\sin x\,\sigma_x+\sin y\,\sigma_y+(m+\cos x+\cos y)\sigma_z .
\]
The target $\Psi_0$ fills the lower band at every momentum. For the stationary state $\rho_L$ require the global squared fidelity
\[
 F_L=\langle\Psi_0|\rho_L|\Psi_0\rangle\ge f_*,\qquad 0<f_*<1
\]
with $f_*$ independent of size. Logarithms are natural unless marked otherwise.

Use translation-invariant, gauge-covariant Gaussian Lindblad dynamics with a number-preserving quadratic Hamiltonian of symbol $h$ and linear creation and annihilation jumps. The gain and loss matrices $G_\pm$ are sums of amplitude outer products in the particle covariance convention. Assume a unique Gaussian stationary state and require every eigenvalue of
\[
 A(k)=-ih(k)-\tfrac12(G_+(k)+G_-(k))
\]
to have strictly negative real part at every sample. Coefficients may depend on size. No uniform damping floor or coefficient cap is imposed. The generator Hamiltonian need not equal the target.

Let $R_{\rm amp}$ bound the Laurent displacement range of each jump column and $R_H$ that of $h$. Count displacements from the translated cell. Set
\[
 R=R_*=\max(R_{\rm amp},R_H),\qquad R_{\rm Gram}\le2R_{\rm amp}.
\]
The lower proof uses only the horizontal degree bound. The upper construction obeys the stated radius even in lattice $\ell^1$ distance.

\sub{Theorem}
For all sufficiently large integer sizes, including odd sizes, the minimum admissible radius satisfies
\begin{equation}
 \boxed{R_{*,\min}(L;f_*)=\Theta_{f_*}\big((\log L)^2\big).}\label{result}
\end{equation}
One logarithm comes from the span of resolved energy scales. A second comes from the accuracy forced by a fixed many-body overlap. We prove the lower bound on the sampled energies themselves. For the upper bound, finite polynomials specify the jumps and the stationary equation produces a rational covariance.
\newpage
\head{2\quad From global fidelity to a sampled polynomial ratio}
Write $u=\|H_0\|_{\rm op}$. With $X=\cos x$, $Y=\cos y$ we have
$u^2=m^2+2+2m(X+Y)+2XY$. For $m>1$ this increases in both coordinates, so $\gamma\le u\le m+2\le4$.

\sub{Block probabilities and the small gap}
Uniqueness and symmetry imply momentum-diagonal particle covariance $C_{ab}=\langle c_b^\dagger c_a\rangle$ and zero anomalous contractions. For the two commuting band number projections let $P_k=n_-(1-n_+)$ and $\delta_k=1-\langle P_k\rangle$. Wick expansion of the product of the even $P_k$ factors across momenta. Thus
\begin{equation}
 F_L=\prod_k(1-\delta_k),\qquad
 \sum_k\delta_k\le-\log F_L\le B_*:=-\log f_* .\label{budget}
\end{equation}
Both $1-n_-$ and $n_+$ are dominated by $1-P_k$. For $s=-\tr(H_0 C)$ the band eigenvalues give $0\le1-s/u=\langle1-n_-+n_+\rangle\le2\delta_k$. This relative estimate has no inverse-gap loss.

Choose the sampled $y$ nearest $\pi$. Write $a=m+\cos y$ and $g^2=(a-1)^2+\sin^2y$. For large $L$, $1/2\le a\le2$ and $g^2\le2\gamma^2$ since $0\le1+\cos y\le\pi^2/(2L^2)$ and $|\sin y|\le\pi/L$. On this row $t=u^2=1+a^2+\sin^2y+2a\cos x$. For $x_j=2\pi j/L$, put $r_j=(s_j+s_{-j})/2$ and $b_j=(\delta_j+\delta_{-j})/2$. Reflection permutes the row modulo $L$ and preserves $u$, so
\begin{equation}
 \sum_j b_j\le B_*,\qquad 0\le1-r_j/u_j\le2b_j.\label{row}
\end{equation}

\sub{Determinants and possible poles}
For dissipator $J\rho J^\dagger-\{J^\dagger J,\rho\}/2$, the fermionic anticommutation relations give $\dot C=-i[h,C]+G_+-\{G_++G_-,C\}/2$. Thus $-AC-CA^\dagger=G_+$ at stationarity. On Hermitian matrices this real four-dimensional system is invertible at each sample. A kernel element $Z$ would equal $e^{vA}Ze^{vA^\dagger}$ for all $v\ge0$, tending to zero at that sample.

Entries and source have degree at most $2R$. Cramer's rule and contraction with $-H_0$ give $s_j=N(x_j)/B(x_j)$ with degrees at most $8R+1,8R$, respectively. The even polynomials
\[
 p=\tfrac12[N(x)B(-x)+N(-x)B(x)],\qquad q=B(x)B(-x)
\]
are polynomials in $t$ of degrees at most $16R+1,16R$ by the cosine recurrence. Thus $r_j=p(t_j)/q(t_j)$ with $q(t_j)\ne0$. Set $T(v)=p(v^2)-v q(v^2)$. Its odd part is nonzero and $n=\deg T\le32R+2$. Since $T(\pm u_j)=q(t_j)(r_j\mp u_j)$, whenever $b_j\le\varepsilon<1/2$,
\begin{equation}
 T(-u_j)\ne0,\qquad
 \left|\frac{T(u_j)}{T(-u_j)}\right|\le\frac{\varepsilon}{1-\varepsilon}.\label{ratio}
\end{equation}
The same denominator factor cancels even if arbitrarily small. No value of $p/q$ between samples is needed.
\newpage
\head{3\quad Discrete lower bound}
\sub{Selecting separated energies}
Let $w=L^{-1/4}$, $\varepsilon=L^{-1/8}$, $\ell=\log(1/(4\gamma))$ and $M=\lfloor\ell/w\rfloor$. Starting at $\log(2\gamma)$, take $M$ consecutive bins of width $w$ in $\log u$, retaining their middle halves. On $x=\pi-\theta$ for $0\le\theta\le\pi/2$,
\[
 u=\sqrt{g^2+4a\sin^2(\theta/2)},\qquad
 0\le u'=a\sin\theta/u\le\sqrt a\le2 .
\]
This branch covers $[2\gamma,1/2]$. Each retained half has energy width at least $2\gamma(e^{w/2}-1)\ge\gamma w$, so its angular preimage contains at least
$L\gamma w/(4\pi)-1=L^{1/4}/(4\pi)-1$ samples. This count allows the half-step for odd $L$. By~\eqref{row} the entire row has at most $B_*L^{1/8}$ indices with $b_j>\varepsilon$. Eventually each retained half contains a good point.

Select one per bin, of energy $v_i$. The $x_i'=\log v_i$ have spacing at least $w/2$. By~\eqref{ratio},
\[
 \log|T(-v_i)/T(v_i)|\ge A_L:=\log((1-\varepsilon)/\varepsilon),
\]
allowing $+\infty$ when $T(v_i)=0$.

\sub{Bounding the contribution of each root}
Factor $T$ over the complex numbers with multiplicities. A zero root contributes zero to the log ratio. For $\alpha\ne0$, put $y_\alpha=\log|\alpha|$. The triangle inequalities give
\[
 \log\frac{|v_i+\alpha|}{|v_i-\alpha|}\le K(|x_i'-y_\alpha|),\qquad
 K(s)=\log\frac{1+e^{-s}}{1-e^{-s}},\quad K(0)=+\infty .
\]
The leading coefficient cancels. No $v_i+\alpha$ vanishes. If one majorant reaches $A_L$, it alone suffices, including at exact interpolation. Otherwise sum all the majorants. Thus
\[
 A_L\le\sum_{\alpha\ne0}\min\{A_L,K(|x_i'-y_\alpha|)\}.
\]
For a fixed root the $k$th nearest distance is at least $(k-1)w/4$ by spacing. The nearest term costs at most $A_L$. Since $K$ decreases, the remaining sum is at most $(4/w)\int_0^\infty K(s)\,ds$. Expanding both logarithms gives a nonnegative series with integral $2\sum_{j\ge0}(2j+1)^{-2}\le4$ by integral comparison. Hence $MA_L\le n(A_L+16/w)$ and
\begin{equation}
 32R+2\ge n\ge\frac{MwA_L}{16+wA_L}\ge\frac{(\log L)^2}{2176}.\label{lower}
\end{equation}
The last step uses $Mw\ge\ell/2$, $\ell\ge(\log L)/4$, $A_L\ge(\log L)/16$ and $wA_L\le1$ eventually. The integral only bounds a discrete sum. No continuous approximation estimate has been assumed.
\newpage
\head{4\quad A finite-range completely positive generator}
\sub{A polynomial on dyadic energy scales}
For the same threshold $f_*$ let
\begin{align*}
 J&=\lceil\log_2(4/\gamma)\rceil, &
 a_j&=2^j\gamma,\\
 p_0&=\left\lceil\frac{\log(2L^2/(1-f_*))}{2\log3}\right\rceil, &
 P(v)&=\prod_{j=0}^J(v+a_j)^{p_0}.
\end{align*}
The degree $D=(J+1)p_0$ is $O_{f_*}((\log L)^2)$. For every $u\in[\gamma,4]$ at least one $a_j$ satisfies $a_j\le u\le2a_j$. That factor obeys $|a_j-u|/(a_j+u)\le1/3$ and all other ratios are at most one. Consequently
\begin{equation}
 P(u)>0,\qquad |P(-u)/P(u)|\le3^{-p_0}.\label{filter}
\end{equation}
Set $h=0$. Take the two gain columns of $V_+=P(-H_0)$ and the two loss columns of $V_-=P(H_0)$. The opposite signs place the larger gain in the lower band.

\sub{Real-space jumps and normalization}
Let $c_x$ now denote the two-component annihilation column at cell $x$. Use the unitary Fourier convention $c_k=L^{-1}\sum_x e^{-ik\cdot x}c_x$ on $L^2$ cells. For each column $\lambda$ expand $V_{\pm,\lambda}(k)=\sum_d v_{\pm,\lambda}(d)e^{-ik\cdot d}$ and implement
\[
 J^+_{x,\lambda}=\sum_d c_{x+d}^\dagger v_{+,\lambda}(d),\qquad
 J^-_{x,\lambda}=\sum_d v_{-,\lambda}(d)^\dagger c_{x+d}.
\]
Indeed the cell transforms $L^{-1}\sum_x e^{\pm ik\cdot x}J^\pm_{x,\lambda}$ equal $c_k^\dagger V_{+,\lambda}(k)$ for gain and $V_{-,\lambda}(k)^\dagger c_k$ for loss. Unitary mixing preserves the sum of dissipators by orthogonality of its columns. Thus the rates are exactly $G_\pm=V_\pm V_\pm^\dagger$ without a volume factor. These translated linear jumps give a completely positive, gauge-covariant dynamics.

\sub{Radius before taking Grams}
Each factor $a_j\id\pm H_0$ has onsite and nearest-neighbor support. Convolution gives $|d|_1\le D$ for every amplitude, so $R_*\le D$ and $R_{\rm Gram}\le2D$. Since $D=o(L)$ there is no support ambiguity from wrapping at large sizes.

To check the actual degree, write $P(v)=E(v^2)+vO(v^2)$. All coefficients of $P$ are positive, so $\deg O=\lfloor(D-1)/2\rfloor$. At $k_y=0$ the off-diagonal entry of $P(H_0)$ is
\[
 \sin k_x\, O\big(1+(m+1)^2+2(m+1)\cos k_x\big).
\]
Only the leading term contributes to harmonic $1+\deg O=\lceil D/2\rceil$, with nonzero coefficient. The displayed columns therefore use radius between $\lceil D/2\rceil$ and $D$.
\newpage
\head{5\quad Stationarity, uniqueness and global fidelity}
\sub{Where the rational denominator comes from}
In the band basis the two rates at a momentum are diagonal. With $S=P(u)^2+P(-u)^2$ their entries are
\[
 \begin{array}{c|cc}
   &\text{lower band}&\text{upper band}\\ \hline
   \text{gain}&P(u)^2&P(-u)^2\\
   \text{loss}&P(-u)^2&P(u)^2
 \end{array}
\]
Since $S>0$, the drift is $-S\id/2$ and the unique stationary covariance at this momentum is
\begin{equation}
 C=\frac{P(-H_0)^2}{P(u)^2+P(-u)^2}.\label{steady}
\end{equation}
The denominator is even in $u$ and hence polynomial in $u^2$. Only the stationary solution requires division. Multiplying both jump families by any common positive scalar multiplies numerator and denominator rates by the same square and leaves the support and covariance unchanged.

\sub{Uniqueness on finite Fock space}
The diagonal rates give separate creation and annihilation dissipators for each band mode $i$, with rates $g_i,l_i$ and $g_i+l_i>0$. On diagonal occupation probabilities each mode flips independently. Its unique stationary occupation is $g_i/(g_i+l_i)$, even if one transition rate vanishes. The product of these Bernoulli laws is the unique stationary diagonal law, since each finite two-state transition matrix converges to its stationary law. This product is Gaussian by factorization of mode occupations.

For completeness group off-diagonal matrix entries by the nonempty set $I$ of modes where their two occupation strings differ. A jump at a differing mode cannot flip both strings simultaneously. Its two anticommutator terms for gain and loss together subtract $(g_i+l_i)/2$ times the entry. At an agreeing mode a simultaneous flip stays in the same group. Its transfer rate in modulus equals the outflow rate, since the fermionic sign has unit modulus. By the triangle inequality the sum $Z_I$ of entry moduli obeys
\[
 D^+ Z_I\le-\tfrac12\Big(\sum_{i\in I}(g_i+l_i)\Big)Z_I,
\]
where $D^+$ denotes the upper right derivative. Every such group decays at fixed $L$. This proves uniqueness without imposing a rate uniform in size.

\sub{Counting both failures in all momentum blocks}
The lower vacancy and upper occupation both equal $e_k=P(-u)^2/S\le3^{-2p_0}$ by~\eqref{filter}. The product law and the definition of $p_0$ give
\[
 F_L=\prod_k(1-e_k)^2\ge1-2L^2 3^{-2p_0}\ge f_* .
\]
Together with~\eqref{lower} this proves~\eqref{result}. The result concerns only the stated mass sequence and zero twists. It gives no bound on preparation time or required coefficient precision.
\head{AI and data disclosures}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

No external datasets were used or generated. The mathematical model and inputs are specified in the article.
\end{document}